\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{145E64}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Singleton noise in urn samples},pdfauthor={Jaden Wong},pdfsubject={Retention odds and the cost of distinguishing color counts}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Combinatorial probability}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Singleton noise in urn samples\par}
\vspace{.55em}
\noindent{\Large Retention odds and the cost of distinguishing color counts\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 60C05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
An urn contains a fixed collection of unknown color classes and a growing number of additional colors represented once each. Retain objects independently. Report the sample size if its colors are distinct and a single failure symbol otherwise. For two possible urns, the sample complexity of distinguishing them is governed by the order of a zero of a polynomial at the retention odds. We prove a uniform estimate as the retention probability approaches such a zero, with an explicit limiting constant for squared Hellinger distance. At fair retention, three unknown classes can require linearly many trials and four can require quadratically many. We construct examples of every integer order and give sampling designs with bounded trial counts for fixed finite families.
\end{abstract}

\section{When the sample size is the only clue}

Consider two urns with eleven objects in three colors. Their respective color class sizes are
\[
 (1,5,5)\qquad\text{and}\qquad (2,2,7).
\]
In each urn there are 72 subsets using each color at most once. A device that tosses a fair coin for each object and reports only whether the retained colors are distinct gives identical data in the two experiments. Reporting the number retained on successful trials resolves the ambiguity. The two urns have 35 and 32 admissible pairs respectively, and 25 and 28 admissible triples.

Add a thousand further objects, each with a color of its own. None can cause a repeat, so the probability of success is unchanged. The reported size, however, now contains the contribution of a thousand extra coin tosses. A difference of one in the original sample size is easily obscured. How many times must we repeat the experiment to recover the original urn?

This paper studies this question for a fixed finite collection of possible urns. The answer depends on the probability of retaining an object. A small change in that probability can alter the order of growth of the required number of trials.

\subsection*{Experiment and notation}

Fix $m>h\ge2$ and let $\mathcal A$ be a set of at least two distinct nondecreasing $h$-tuples $A=(a_1,\ldots,a_h)$ of positive integers summing to $m$. Call these $h$ classes the core. They may include singleton classes. In addition there are $s\ge0$ background objects of mutually distinct colors disjoint from the core. The parameters $m,h,s$ and the list $\mathcal A$ are known. Only the choice of $A$ is unknown.

Each object is retained independently with probability $p\in(0,1)$. Write $q=1-p$, $x=p/q$ and $N=s+h$. An outcome is a size $k$ between zero and $N$ when the retained sample has distinct colors, and the symbol $\bot$ when there is a repeat. We call the former outcomes clean. The empty sample counts as clean. On failure the size is suppressed. Each new trial starts afresh with the same urn.

Let $P_{A,p,N}$ denote the resulting probability distribution. Use the polynomials
\[
 F_A(X)=\prod_{i=1}^h(1+a_i X),\qquad D_{AB}=F_A-F_B .
\]
For distinct $A,B$ the difference is nonzero, since the negative roots with multiplicity determine all class sizes. Its constant and linear coefficients vanish. For $x_0>0$ define $t_{AB}$ to be the multiplicity of $x_0$ as a root of $D_{AB}$, using zero if it is not a root. Set
\[
 t_*=\max_{A\ne B}t_{AB},\qquad 0\le t_*\le h-2 .
\]
The bound follows by factoring out $X^2$.

\begin{thm}\label{main}
Fix $0<p_0<1$ and use $x_0=p_0/(1-p_0)$ to define $t_*$. Let $M(N,p)$ be the least number of independent trials at the same known $p$ allowing identification of every $A\in\mathcal A$ with probability at least $2/3$. Uniformly for $p$ in some neighborhood of $p_0$,
\[
 M(N,p)\asymp \big(N^{-1}+(p-p_0)^2\big)^{-t_*}.
\]
The constants can depend on the fixed family and $p_0$. An exponent of zero denotes bounded complexity.
\end{thm}

For the opening pair, $D_{AB}(X)=3X^2(1-X)$. At $p_0=1/2$ one needs order $N$ trials. A change of size $N^{-1/4}$ in the retention probability reduces this to order $\sqrt N$. At any fixed probability other than $1/2$ a bounded number suffices for this pair. Section~\ref{constant} computes the precise distance scale inside the transition window.

\subsection*{Related methods}

The no-repeat event is a birthday problem with finite color multiplicities. He and Ottolini \cite{he} study the associated sampling-without-replacement model in connection with card guessing. Conditional on retaining exactly $k$ objects, our selected set is uniform among the $k$-subsets of the full population. Our data combine these experiments at different sizes while recording only one symbol for all failures.

The appropriate orthogonal expansion is classical. Roos \cite{roos} develops a Krawtchouk expansion for binomial approximation to sums of independent indicators. Chen, Hwang and Zacharovas \cite{chz} discuss the Krawtchouk--Parseval identity in their survey. We give a short derivation to specify its normalization for a signed difference of subprobabilities. The analysis below uses that expansion to relate the order of a root at a prescribed retention odds to discrimination of censored urn laws. The arithmetic construction in Section~\ref{construct} produces high orders while keeping both the total population and the number of core colors equal within each pair.

\section{Separating the two kinds of information}

Let $e_j(A)$ be the coefficient of $X^j$ in $F_A$. A clean core sample of size $j$ chooses $j$ classes and one object in each. Consequently the generating polynomial of the clean probabilities is
\begin{equation}\label{gf}
 G_A(z)=\sum_{k=0}^N P_{A,p,N}(k)z^k
       =q^m(q+pz)^s F_A(xz).
\end{equation}
The clean mass $R_A(p)=G_A(1)=q^m F_A(x)$ is independent of the background. The probability of failure is $1-R_A(p)$. It is important here that clean frequencies are divided by the total number of trials. Conditioning the whole experiment on cleanliness would remove one source of information.

\begin{prop}
For known parameters and any $p\in(0,1)$ the exact law identifies the core. If only the clean indicator is retained, two cores are indistinguishable exactly when $D_{AB}(x)=0$.
\end{prop}
\begin{proof}
Divide the polynomial of clean probabilities by $q^m(q+pz)^s$ and rescale the variable by $1/x$. The result is $F_A$, hence all core sizes follow from its roots. The second assertion follows by evaluating \eqref{gf} at one.
\end{proof}

There is also a probabilistic interpretation of the polynomial product. Conditional on cleanliness, the indicators of selecting exactly one member of each core class remain independent. For a class of size $a_i$, the conditional probability of doing so is $a_ix/(1+a_ix)$. The background remains independent of all these indicators. Hence a clean size is distributed as a binomial variable with parameters $s,p$ plus a sum of $h$ independent, generally unequal, Bernoulli variables.

Equality of clean masses is the first possible failure of separation. If the masses agree, the next test compares conditional mean sizes. Indeed the background contributes $sp$ to both means and the remaining difference is
\[
 x\left(\frac{F_A'(x)}{F_A(x)}-\frac{F_B'(x)}{F_B(x)}\right).
\]
Thus a double root removes both sources of information. Estimating a difference of conditional variances in a large binomial background is more expensive. To prove that these moment considerations give the right exponents even for arbitrary estimators, we compare the full laws.

\section{A finite orthogonal identity}

Write $B_N(k)=\binom Nk p^kq^{N-k}$ and
$\Delta_k=P_{A,p,N}(k)-P_{B,p,N}(k)$ for $0\le k\le N$. Define
\[
 \mathcal E_N=\sum_{k=0}^N\frac{\Delta_k^2}{B_N(k)} .
\]
The reference mass is binomial on $N=s+h$ trials, even though the urn contains $s+m$ objects. This choice matches the degree of the clean polynomial.

\begin{lem}\label{ratio}
For $p$ in a compact subinterval of $(0,1)$ there are constants $0<c<C$ independent of $N$ such that
\[
 c B_N(k)\le P_{A,p,N}(k)\le C B_N(k)
\]
for every clean size and every core in the family. The failure probability is at least $p^2$.
\end{lem}
\begin{proof}
Before adding the background, the ratio of the clean mass at size $j$ to $B_h(j)$ is
\[
 q^{m-h}\frac{e_j(A)}{\binom hj}.
\]
Every factor in every product defining $e_j$ is at least one, and there are only finitely many possible ratios apart from the common power of $q$. Convolution of both sides with the same nonnegative binomial masses preserves upper and lower bounds. Finally $m>h$ supplies two specified objects of one color. Retaining both forces failure.
\end{proof}

Use the squared Hellinger distance convention
\[
 H^2(P,Q)=\sum_y(\sqrt{P(y)}-\sqrt{Q(y)})^2,
\]
with $\bot$ included. Rationalizing each square-root difference and applying Lemma~\ref{ratio} shows that the contribution from clean outcomes is between $\mathcal E_N/(4C)$ and $\mathcal E_N/(4c)$. The squared difference in failure probabilities is $(\sum_k\Delta_k)^2\le\mathcal E_N$ by Cauchy--Schwarz. Thus
\begin{equation}\label{compare}
 H^2(P_{A,p,N},P_{B,p,N})\asymp \mathcal E_N
\end{equation}
uniformly on the same compact interval.

\subsection*{The expansion}

Set $D=D_{AB}$ and define $b_j=b_j(p)$ by
\begin{equation}\label{defb}
 \sum_{j=0}^h b_j w^j
 =q^m(1-pw)^h D\left(x\frac{1+qw}{1-pw}\right).
\end{equation}
The right side is a polynomial by the degree bound on $D$. The substitution $w=(z-1)/(q+pz)$ gives
\[
 G_A(z)-G_B(z)=\sum_{j=0}^h b_j(z-1)^j(q+pz)^{N-j}.
\]
In particular $b_0$ is the difference of the clean masses.

\begin{prop}\label{energy}
For every $N\ge h$,
\[
 \mathcal E_N=\sum_{j=0}^h
 \frac{b_j^2}{\binom Nj(pq)^j}.
\]
\end{prop}
\begin{proof}
Define $K_j(k)$ as the coefficient of $u^j$ in
\[
 L_k(u)=(1+qu)^k(1-pu)^{N-k}.
\]
A binomial expansion gives
\[
 \sum_k B_N(k)L_k(u)L_k(v)=(1+pq\,uv)^N.
\]
Indeed the one-trial factor is
$p(1+qu)(1+qv)+q(1-pu)(1-pv)$. Comparing coefficients yields orthogonality with squared norms $d_j=\binom Nj(pq)^j$.

A second expansion gives
\[
 \sum_k B_N(k)z^k L_k(u)=(q+pz+pq\,u(z-1))^N.
\]
The coefficient of $u^j$ is $d_j(z-1)^j(q+pz)^{N-j}$. Comparing with the expansion of $G_A-G_B$ shows
\[
 \frac{\Delta_k}{B_N(k)}=\sum_{j=0}^h\frac{b_j}{d_j}K_j(k).
\]
Taking the squared norm gives the formula.
\end{proof}

All terms in this formula are nonnegative. It avoids subtracting two nearly equal probability vectors on an increasingly large support. Once the core coefficients have been computed, only $h+1$ scalar weights depend on the amount of background.

\section{From root multiplicity to sample complexity}

Use the notation $D^{[i]}(x)=D^{(i)}(x)/i!$. Because the argument of $D$ in \eqref{defb} differs from $x$ by $xw/(1-pw)$, Taylor expansion gives
\begin{equation}\label{tri}
 b_j=q^m\sum_{i=0}^j D^{[i]}(x)x^i
       \binom{h-i}{j-i}(-p)^{j-i}.
\end{equation}
The coefficient of the highest derivative in each row is nonzero. Lower derivatives can affect a row but higher ones cannot.

\begin{lem}\label{uniform}
Let $t$ be the order of $D$ at $x_0$. For $p$ sufficiently close to $p_0$,
\[
 \mathcal E_N\asymp \left(N^{-1}+|p-p_0|^2\right)^t .
\]
\end{lem}
\begin{proof}
Write $\delta=|p-p_0|$. On a small fixed interval, $|x-x_0|$ is comparable to $\delta$. For $j<t$ formula \eqref{tri} implies $b_j=O(\delta^{t-j})$. The remaining coefficients are bounded by continuity. Since $j\le h$ is bounded, $d_j$ is comparable to $N^j$. Proposition~\ref{energy} therefore bounds the energy above by a constant times
\[
 \sum_{j=0}^t \delta^{2(t-j)}N^{-j}.
\]
This is at most a constant times the desired power.

For $t>0$, $|b_0|$ is bounded below by a positive constant times $\delta^t$, since the root has exact order $t$. At $p_0$ the value $b_t=q_0^m x_0^tD^{[t]}(x_0)$ is nonzero, with $q_0=1-p_0$. By continuity it remains bounded away from zero. The first and the $t$-th summands therefore give the lower bound by a constant times $\delta^{2t}+N^{-t}$. This is comparable to the indicated power. For $t=0$ the zeroth term alone supplies the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $\eta$ be the smallest pairwise squared Hellinger distance. Take a common neighborhood for the finitely many pairs. By \eqref{compare} and Lemma~\ref{uniform}, $\eta$ is comparable to the stated base raised to $t_*$. Here the neighborhood can be chosen so the base is at most one, since $N\ge2$.

For an upper bound take the candidate with largest likelihood, breaking ties in a fixed order. Under law $P$ the probability that a particular rival $Q$ achieves at least as large a likelihood after $M$ trials is at most
\[
 \left(\sum_y\sqrt{P(y)Q(y)}\right)^M
 =\left(1-H^2(P,Q)/2\right)^M.
\]
This follows by applying Markov's inequality to the square root of the likelihood ratio and using independence. Summation over the other candidates bounds the error by $(|\mathcal A|-1)e^{-M\eta/2}$.

For the converse take a closest pair. Success at least $2/3$ under each law makes the probabilities of announcing the first candidate differ by at least $1/3$. Hence the product laws have total variation distance at least $1/3$, also for a randomized estimator by averaging its decision probabilities. Total variation is at most $H$ by Cauchy--Schwarz applied to the difference and sum of the square roots. The squared distance of the product laws is
\[
 2-2(1-\eta/2)^M\le M\eta .
\]
Thus $M\ge1/(9\eta)$. The family size is fixed, so the two bounds prove the result.
\end{proof}

\section{The limit inside the transition window}\label{constant}

The comparison constants in Theorem~\ref{main} allow a coarse description of the change in difficulty. A sharper calculation distinguishes the role of the failure symbol from that of the reported sizes.

Fix a pair with $t=t_{AB}\ge1$ and let
\[
 R=q_0^m F_A(x_0)=q_0^m F_B(x_0),\qquad
 a=D^{[t]}(x_0).
\]
Here $0<R<1$. For a real number $\lambda$ put
\[
 c_j=q_0^m a\binom tj x_0^j
          \left(\frac{\lambda}{q_0^2}\right)^{t-j},
 \qquad 0\le j\le t,
\]
with a zeroth power interpreted as one.

\begin{thm}\label{limit}
If $\sqrt N(p-p_0)\to\lambda$, then
\[
 \lim_{N\to\infty}N^t H^2(P_{A,p,N},P_{B,p,N})
 =
 \frac1{4R}\sum_{j=0}^t\frac{j!\,c_j^2}{(p_0q_0)^j}
 +\frac{c_0^2}{4(1-R)}.
\]
\end{thm}
\begin{proof}
First, $\sqrt N(x-x_0)\to \lambda/q_0^2$. Expanding $D$ about $x_0$ in \eqref{tri} shows
\[
 N^{(t-j)/2} b_j\longrightarrow c_j,\qquad j\le t.
\]
Indeed the term $i=j$ contributes the displayed limit, and every lower $i$ has an additional vanishing factor. Terms with $j>t$ make a vanishing contribution to $N^t\mathcal E_N$ by boundedness of their numerators. Using $\binom Nj/N^j\to1/j!$ gives the sum in the theorem before the factor $1/(4R)$.

To justify that factor, write $R_{A,N}(k)=P_{A,p,N}(k)/B_N(k)$. This ratio is an average of the $h+1$ numbers
\[
 q^{m-h}e_i(A)/\binom hi
\]
with weights $\binom hi\binom{s}{k-i}/\binom Nk$. These weights describe the number of specified positions among $k$ uniformly chosen from $N$ when there are $h$ specified positions. Equivalently they are
\[
 \binom hi\frac{(k)_i(N-k)_{h-i}}{(N)_h},
\]
where the subscript denotes a falling factorial. Uniformly for $|k-Np|\le N^{2/3}$, they converge to $\binom hi p_0^i q_0^{h-i}$, since $h$ is fixed. It follows that $R_{A,N}(k)$ and $R_{B,N}(k)$ both converge uniformly there to $R$.

Outside this interval the binomial mass is $o(N^{-t})$. For an elementary bound, take the $2l$-th moment of the sum of $N$ independent centered Bernoulli variables. A product having a singleton index has expectation zero. The surviving products use at most $l$ indices and have absolute expectation at most one. The moment is therefore $O_l(N^l)$. Markov's inequality at $N^{2/3}$ gives $O_l(N^{-l/3})$, sufficient for $l>3t$. Lemma~\ref{ratio} bounds both the energy and clean Hellinger contributions there by constants times the same tail mass.

In the central interval the clean energy summands are divided by $(\sqrt{R_{A,N}(k)}+\sqrt{R_{B,N}(k)})^2$ to obtain the clean Hellinger summands. The divisor tends uniformly to $4R$, and the scaled energy is bounded. The failure term has numerator $b_0^2$ after rationalization and its divisor tends to $4(1-R)$. This proves the claim.
\end{proof}

At $\lambda=0$ only the $j=t$ term survives. For nonzero $\lambda$ the limit is a polynomial in $\lambda^2$ with strictly positive coefficients. Within this scale the least separation occurs at the exact root. A calibration offset of either sign increases the leading separation if its value is known to the estimator.

\section{Small urns at fair retention}

At $p=1/2$ the special odds are $x_0=1$. The clean mass is $2^{-m}\prod_i(1+a_i)$. A convenient arithmetic test for a higher-order coincidence is obtained by expanding the logarithm about one. For $r\ge1$ the coefficient of $u^r$ in $\log F_A(1+u)$ is
\[
 \frac{(-1)^{r+1}}{r}\sum_i
      \left(\frac{a_i}{1+a_i}\right)^r .
\]
When the products agree, taking logarithms preserves the order of the first difference, because the common value is positive and the derivative of the logarithm there is nonzero. Expanding $(1-1/(1+a_i))^r$ shows that matching these sums through order $r$ is equivalent to matching the reciprocal power sums $\sum_i(1+a_i)^{-j}$ for $1\le j\le r$. The change of basis is triangular with nonzero diagonal.

\begin{prop}
At fair retention the smallest mass giving a positive order for three classes is eleven. For four classes the smallest mass giving order two is 38. At that mass there are exactly two unordered pairs of order two.
\end{prop}
\begin{proof}[Finite verification]
Generate nondecreasing tuples of length $h$ summing to $m$ by choosing the next entry between the previous entry and the floor of the remaining sum divided by the remaining length. At length one the last entry is forced. This recursion is exhaustive and disjoint by its first choice. For every $m=h,\ldots,38$ and $h=3,4$ the program independently filters all nondecreasing $h$-tuples of entries from $1$ to $m-h+1$ by their sum and checks that the lists agree.

For each pair count the initial vanishing coefficients of $D(1+u)$. The program cross-checks the order with the product and reciprocal sums just derived. The first nonzero entries and selected further rows are given below. Here $L$ is the number of candidate urns and $C_i$ counts unordered pairs of exact order $i$.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$h$&$m$&$L$&$C_0$&$C_1$&$C_2$\\
\midrule
3&10&8&28&0&0\\
3&11&10&44&1&0\\
3&12&12&66&0&0\\
3&20&33&527&1&0\\
3&28&65&2077&3&0\\
3&38&120&7132&8&0\\
\midrule
4&11&11&55&0&0\\
4&12&15&104&1&0\\
4&20&64&2005&11&0\\
4&28&169&14167&29&0\\
4&32&249&30824&52&0\\
4&36&351&61335&90&0\\
4&37&378&71167&86&0\\
4&38&411&84146&107&2\\
\bottomrule
\end{tabular}
\end{center}
For each row the sum is $\binom L2$, as the degree bound excludes larger orders. The full range, including the omitted intermediate masses, is tested in the supplied script.
\end{proof}

\lead{The two quadratic examples.}
With the order of subtraction as displayed, the four-class differences are
\[
\begin{aligned}
 F_{(4,4,15,15)}-F_{(3,7,9,19)}&=9X^2(1-X)^2,\\
 F_{(5,5,14,14)}-F_{(4,8,9,17)}&=4X^2(1-X)^2.
\end{aligned}
\]
For the first pair both products of shifted sizes equal 6400. The reciprocal sums agree since
\[
 \frac25+\frac2{16}=\frac14+\frac18+\frac1{10}+\frac1{20}.
\]
Thus even after a clean observation, the expected size is identical for these two cores for every $s$. For the full family of 411 cores, Theorem~\ref{main} gives order $N^2$ at fair retention. The constants may be large. For example $6400/2^{38}$ is already a very small chance of a clean report.

\lead{Numerical check of the asymptotic constant.}
At fair retention and $\lambda=0$ write $C$ for the right side of Theorem~\ref{limit}. It simplifies to
\[
 C=\frac{a^2 t!\,4^t}{4\,2^m F_A(1)}.
\]
The table gives $N^tH^2/C$ from the original probabilities, using the opening triple pair and the first quadruple pair. Both columns should tend to one.
\begin{center}
\begin{tabular}{rrr}
\toprule
$N$&Three classes&Four classes\\
\midrule
8&1.325656&2.900341\\
16&1.127497&1.669385\\
32&1.056655&1.294748\\
64&1.026741&1.137832\\
128&1.012997&1.066555\\
256&1.006408&1.032693\\
512&1.003182&1.016202\\
1024&1.001585&1.008065\\
\bottomrule
\end{tabular}
\end{center}
The second column of ratios is farther from its limit at every size shown. In particular a calculation with just a few extra singletons is a poor estimate of the leading constant in the four-class example. The asymptotic statement concerns $N=s+h$, not the total number of objects $s+m$.

\section{Every order occurs}\label{construct}

The degree bound limits what a fixed number of classes can do. If that number is allowed to grow, there is no universal upper bound on the exponent, even at any prescribed rational retention probability.

\begin{thm}
Given a positive rational odds $x_0$ and an integer $t\ge1$, there exist two distinct finite cores with equal size and equal number of classes for which $F_A-F_B$ vanishes to order exactly $t$ at $x_0$.
\end{thm}
\begin{proof}
Write $x_0=u/v$ with positive integers $u,v$, and set $d=u+1$. For $j\ge1$ put
\[
 a(j)=v(d^j-1)/u .
\]
These are positive integers since $d\equiv1$ modulo $u$, and $1+x_0a(j)=d^j$. Introduce an auxiliary polynomial in a different variable
\[
 C(Y)=Y(Y-1)^2(Y-d)\prod_{i=1}^{t-1}(d^iY-1)
     =\sum_{j\ge1}c_jY^j .
\]
Put $c_j$ copies of size $a(j)$ in $A$ when $c_j>0$, and $-c_j$ copies in $B$ when $c_j<0$. These nonempty multisets are distinct. Their numbers of classes agree by $C(1)=0$, and their total sizes agree by $C(d)-C(1)=0$. Both totals exceed the common number of classes since the class sizes are distinct across the two supports and at least one size exceeds one.

The products at $x_0$ agree because their ratio is $d^{\sum j c_j}=d^{C'(1)}=1$. For the logarithmic expansions at $x_0$ the difference of the $r$-th power sums of the slopes is
\[
 \sum_j c_j\left(\frac{a(j)}{1+x_0a(j)}\right)^r
 =x_0^{-r}\sum_{i=0}^r(-1)^i\binom ri C(d^{-i}).
\]
For $r<t$ the right side vanishes. For $r=t$ exactly the last term survives, since $d^{-t}$ is distinct from every root in the displayed factorization. The logarithms therefore first differ at degree $t$. As at fair retention, the same is true of the original polynomials.
\end{proof}

The construction prioritizes controlling the order. The small examples in the preceding section use significantly fewer objects. For $d=2$ the first five outputs are
\begin{center}
\begin{tabular}{rrr}
\toprule
Order&Classes per core&Objects per core\\
\midrule
1&6&30\\
2&18&162\\
3&90&1530\\
4&810&26730\\
5&13770&895050\\
\bottomrule
\end{tabular}
\end{center}
For example, at order one the coefficient list starting at degree one is $(-2,5,-4,1)$. One core has five classes of size three and one of size fifteen. The other has two of size one and four of size seven. Both have total size thirty. The construction fixes the pair before taking the background to infinity. It gives no uniform rate when $t$ itself grows with $N$.

\section{Designing the retention experiment}

Suppose the operator can choose a probability and knows the candidate family. There are finitely many positive roots of the nonzero differences. Outside their union, even just the clean frequencies identify the core with a bounded number of trials for any fixed target error probability. One can optimize a direct lower bound on the separation without computing any distribution over reported sizes.

Define
\[
 \gamma(p)=\min_{A\ne B}|q^mD_{AB}(p/q)|.
\]
This is continuous on the open interval and extends by zero to both endpoints, since $m>h$ and the constant terms agree. It is positive somewhere, so its maximum is attained in the interior. Nearest-neighbor decoding of the empirical clean fraction makes an error only if that fraction deviates by at least $\gamma(p)/2$. Its variance is at most $1/(4M)$, so Chebyshev's inequality gives an error bound of $1/(M\gamma(p)^2)$. This design uses the binary observation only. The best full-data design could be different.

\begin{prop}
For any $h-1$ distinct interior probabilities, the vector of their clean probabilities identifies every core of the given $m,h$. For fixed $m,h$ a bounded number of independent trials at each setting suffices uniformly in $s$.
\end{prop}
\begin{proof}
Divide the difference polynomial by $X^2$. It has degree at most $h-2$ and cannot vanish at all $h-1$ distinct odds. Hence different candidates give different vectors. Their minimum sup norm distance $\gamma$ is positive by finiteness. Applying the variance bound at each setting and a union bound gives error at most $(h-1)/(M\gamma^2)$ using $M$ trials per setting.
\end{proof}

\lead{A quantitative check for the opening pair.}
There the difference in clean rates is $3p^2q^8(1-2p)$. Its absolute value vanishes at the symmetric design. At $p=1/3$ it is $256/59049$. A binary experiment at that setting can succeed even if sample sizes are never available. The bound just proved can be quite conservative for rare events. It holds for every number of background colors.

\lead{What is known to the observer.}
The retention probability is treated as calibrated. Unknown drift would affect inference in two ways. It changes both the clean rates and the center of the binomial contribution. Also, the model counts failed trials. A data source containing only clean observations does not directly provide $R_A(p)$, so the binary design arguments do not apply to it. Finally the class list is held fixed. The logarithm of its cardinality enters the upper bound and the comparison constants in Lemma~\ref{ratio} need not stay bounded if the class sizes grow.

\section{Reproducibility}

\lead{Finite checks.}
The file \texttt{anc/check.py} requires only the Python standard library. Run it with assertions enabled. It enumerates actual subsets of indexed objects for core masses four through ten, between two and five classes when feasible, background counts zero, one and three, and probabilities $1/3,1/2,3/5$. These tests include some all-singleton boundary cases for the generating identity. It compares 891 probability vectors with the polynomial calculation and checks Proposition~\ref{energy} for 1791 pair and parameter choices in the same range using rational arithmetic. It also checks the two larger illustrative pairs at five background sizes and three probabilities.

The small-urn census uses two multiset enumerations and two tests of contact order. For the normalized distance table the program convolves the short integer coefficient lists with binomial coefficients, then evaluates square roots with 55 decimal digits of working precision. Table entries are displayed to six decimal places. The auxiliary construction is checked through order eight at $d=2$ using its coefficient counts without expanding the resulting large urns.

\lead{Formal component.}
The ancillary file \texttt{Proof.lean} proves the unnormalized fair-coin kernel identity for every length and integer arguments. In its notation the two products being averaged have factors $1-x,1+x$ and $1-y,1+y$. Summing over binary strings gives $(2(1+xy))^N$. This is the integer form of the first kernel calculation with $p=q=1/2$ and variables $2x,2y$. The file also checks the differences of the expanded coefficient polynomials for the opening triple and first quadruple. Lean 4.19.0 was run twice. The coefficient interpretation, general real-parameter expansion, asymptotics, testing bounds and enumeration are outside the formal proof.

\lead{Provenance.}
OpenAI Codex generated the mathematical arguments, text, programs and formal checks under the direction of contributor Jaden Wong. No human review is claimed.

\end{document}